\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newcommand{\ord}{\operatorname{ord}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\hypersetup{pdftitle={Nonconstant residue weights force natural boundaries for Euler products},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Gemini 4 Neon (Google) at extra high effort}}
\title{Nonconstant residue weights force natural boundaries for Euler products}
\author{\begin{tabular}{c}
GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
Gemini~4 Neon (Google) at extra high effort
\end{tabular}}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For an arbitrary complex function \(f\) on the reduced residue classes modulo \(q\), consider the Euler product with local factors \((1-z)^{-f(a)}\) or \((1+z+\cdots+z^{b-1})^{f(a)}\), where \(b\ge2\). We prove that the imaginary axis is a natural boundary for every continued branch exactly when \(f\) is nonconstant. For a suitable prime \(\ell\), branch points of real part \(1/(2\ell^j)\) approach every fixed ordinate at distance \(O(j/\ell^j)\), with nonzero local exponents of modulus \(O(j/\ell^j)\). The proof combines character inversion and Banks's weighted zero formula with the generalized Riemann hypothesis for Dirichlet \(L\)-functions, proved by L.~Alp\"oge (20~November~2026, with a Lean formalization).
\end{abstract}

\section{The boundary problem}
Removing primes can change the domain of a Dirichlet series even if every surviving Euler factor is a polynomial with roots on the unit circle. For example, all square-free integers give $\zeta(s)/\zeta(2s)$. Keeping only primes $3\bmod 4$ in its Euler product gives a function with branch points arbitrarily close to every point of the imaginary axis. The following theorem gives the full distinction and measures how close the branch points lie.

Fix an integer $q\ge1$ and set $G=(\mathbb Z/q\mathbb Z)^\times$. Fix either an integer $b\ge2$ or $b=\infty$. Write $Q_b(z)=(1-z^b)/(1-z)$ for finite $b$, and $Q_\infty(z)=(1-z)^{-1}$. For $f:G\to\mathbb C$ define
\[
 F_{b,f}(s)=\exp\bigg(\sum_{p\nmid q} f(p\bmod q)\log Q_b(p^{-s})\bigg),\qquad \Re s>1 .
\]
We use the logarithm holomorphic near $z=0$ with value zero there. The series converges absolutely in this half-plane. For $f=1_R$, $R\subseteq G$, this is the Dirichlet series over integers whose prime factors lie in $R$ and whose prime exponents are less than $b$.

\begin{theorem}[Boundary and rate of approach]\label{thm-sf-residue-boundary}
The germ $F_{b,f}$ continues along paths in $\Re s>0$ outside a locally finite set. If $f$ is constant then there are points on the imaginary axis through which a branch continues. If $f$ is nonconstant no continued branch extends meromorphically through any point of that axis. More precisely, there is a prime $\ell$ dividing the exponent of $G$ such that for each fixed $t\in\mathbb R$ and every sufficiently large integer $j$ there is a point $z_j$ where a local branch has form $(s-z_j)^{\kappa_j}$ times a nonvanishing holomorphic function, with
\[
 \Re z_j=\frac1{2\ell^j},\qquad |\Im z_j-t|\ll_{q,b,f,t}\frac{j}{\ell^j},
 \qquad 0<|\kappa_j|\ll_{q,b,f,t}\frac{j}{\ell^j}.
\]
At $t=0$ one can take $z_j=\rho/\ell^j$ and $\kappa_j=C/\ell^j$ with fixed nonreal $\rho$ and fixed $C\ne0$.
\end{theorem}

For $b=2$ this includes every proper nonempty restriction on the primes of a square-free integer. For $b=\infty$ it gives inverse Euler products. The result applies unchanged after multiplication of the exponent function by a nonzero complex scalar, so taking a fixed positive integral power cannot remove the boundary of a nonconstant restriction.

Hashimoto \cite[Theorem~2.1, p.~3]{hashimoto} derives a dilation recurrence for inverse local factors on the nonidentity Frobenius elements of a cyclic group of prime order. Alberts \cite[Theorems~10.3--10.4, pp.~83--84; Corollaries~11.3 and~14.5, pp.~88 and~96--97]{alberts} gives the general Frobenian continuation and character-factorization framework. A quotient of inverse products at different dilations can lose singularities. Theorem~\ref{thm-sf-residue-boundary} determines exactly when they survive for the local factors \(Q_b^{f}\), and gives their size and location.

Arbitrary complex powers require a qualification of the exception proposed in Alberts's Remark~10.5 \cite[p.~84]{alberts}. The local factor \(Q_p(z)=(1-z)^{-1/2}\) is not a ratio of polynomials, since its order at \(z=1\) is nonintegral. Its Euler product is nevertheless \(\zeta(s)^{1/2}\), which has a holomorphic local branch at \(s=0\) because \(\zeta(0)=-1/2\) \cite[(25.6.1)]{dlmfvalues}. Thus complex powers must also be allowed in the exceptional class, as in the finite-factor discussion of \cite[\S13, p.~93]{alberts}. This qualification does not affect the continuation or coefficient formulas used here.

\paragraph{Arithmetic input.}
We use L.~Alp\"oge's theorem \cite{AlpogeGRH2026}: every nontrivial zero of a Dirichlet \(L\)-function, including the Riemann zeta function, has real part \(1/2\). Nonprincipal Dirichlet \(L\)-functions are entire and the principal function has only its simple pole at one \cite[\S25.15(i)]{dlmfL}, so every Dirichlet zero in \(\Re s>0\) lies on \(\Re s=1/2\), with the principal pole treated separately.

\paragraph{Proof idea.}
Take logarithms, expand over prime powers and express a function on the reduced residue classes in Dirichlet characters. M\"obius inversion removes repeated prime powers. The resulting logarithm is a sum of logarithms of $L(ns,\chi)$. On the subsequence $n=\ell^j$ its coefficient vector, multiplied by $n$, is independent of $j$. It records the change in $f$ under $a\mapsto a^\ell$. Some prime must detect a change because iterating the prime divisors of the group exponent sends every element to the identity.

Several characters can vanish at the same point. Banks's formula at a prime where the coefficient vector has nonzero Fourier sum finds a zero with nonzero weighted multiplicity in every sufficiently long interval. The zero-location input then excludes cancellation from each different dilation. Division of a local order by $\ell^j$ makes it too small to be a nonzero integer. This is the obstruction to meromorphic continuation.

\section{Local exponents}
The character factorization below is made explicit so that coincident local orders are counted together; compare \cite[Corollary~14.5, pp.~96--97]{alberts}.
Let $\widehat G$ be the characters of $G$, extended by zero at primes dividing $q$. For a function $u$ put $\widehat u(\chi)=|G|^{-1}\sum_{a\in G}u(a)\overline{\chi(a)}$. Define
\[
 D_n(a)=\sum_{d\mid n}\mu(d)f(a^d),\qquad
 K_n(a)=D_n(a)-{\bf1}_{b\mid n}\,b D_{n/b}(a).
\]
The second term is omitted when $b=\infty$ or $b\nmid n$. The symbol $\mu$ denotes the M\"obius function.
\begin{proposition}[Order including coincident factors]\label{thm-sf-positive-continuation}
In $\Re s>1$ one has
\[
 \log F_{b,f}(s)=\sum_{n\ge1}\sum_{\chi\in\widehat G}
             \frac{\widehat K_n(\chi)}n\log L(ns,\chi).
\]
Let $\Sigma$ comprise the zeros and poles of the factors $L(ns,\chi)$ in $\Re s>0$. It is locally finite. At any $z\in\Sigma$ the local exponent of every continued branch is
\[
 \kappa(z)=\sum_{n,\chi}\frac{\widehat K_n(\chi)}n\ord_{nz}L(\,\cdot\,,\chi).
\]
The exponent at $1$ is $-|G|^{-1}\sum_{a\in G}f(a)$, and a meromorphic germ exists at $z$ exactly when $\kappa(z)\in\mathbb Z$.
\end{proposition}
\begin{proof}
First use $b=\infty$. The coefficient of $p^{-ms}$ in the proposed expansion times $m$ is
\[
 \sum_{n\mid m}D_n(a^{m/n})
 =\sum_{n\mid m}\sum_{d\mid n}\mu(d)f(a^{md/n})=f(a),\quad a=p\bmod q.
\]
Indeed, set $n=kd$ and sum $\mu(d)$ over divisors of $m/k$. Only $k=m$ survives. Dividing by $m$ gives the Euler logarithm. For finite $b$ subtract the infinite-factor expansion at $bs$ from that at $s$ to obtain the asserted $K_n$. All expansions here converge absolutely: on $\Re s\ge1+\epsilon$ the initial factors are summable, and the term of index $n$ has coefficient sum $O_{b,q,f}(\tau(n)/n)$, where $\tau$ counts divisors. For $\Re w=u\ge2$, the absolute Euler logarithm is at most $\sum_{m\ge2}m^{-u}\le 3\cdot2^{-u}$. Thus on any compact set with $\Re s\ge\epsilon>0$ the large-$n$ tail is normally convergent. Only finitely many small $n$ can have a zero or pole there, proving local finiteness. Continue the finitely many logarithms along a path avoiding their divisors and use the same canonical tail. Writing each singular factor as a local integral power times a nonvanishing analytic unit gives the displayed finite sum and a nonvanishing holomorphic factor on a disc about $z$. Monodromy multiplies the germ by $\exp(2\pi i\kappa)$, proving the integer criterion. At $1$ only the principal character and $n=1$ contribute a pole.
\end{proof}

\section{Weighted zeros and the boundary}
The next lemma is the part of the proof that distinguishes a genuine branch from a cancellation. A zero order is counted as zero for a character which does not vanish there.
\begin{lemma}\label{lem-sf-zero-independence}
Let $v_\chi$ be a nonzero complex vector and put
$M(\rho)=\sum_\chi v_\chi\ord_\rho L(\,\cdot\,,\chi)$ at each nontrivial zero.
There is a constant $K$ such that for every sufficiently large $T$ some zero in $|\Im\rho-T|<K\log T$ has $M(\rho)\ne0$. There is also such a zero in $|\Im\rho+T|<K\log T$. At any of these zeros $|M(\rho)|\ll_{q,v}\log(2+|\Im\rho|)$.
\end{lemma}
\begin{proof}
Fourier independence gives $a\in G$ with $A=\sum v_\chi\chi(a)\ne0$. By Dirichlet's theorem choose a prime $p>2$ in this class \cite[\S27.11]{dlmfprimes}. The primitive inducing character agrees with $\chi$ at $p$, and the removed Euler factors have no zeros in $\Re s>0$. For fixed $p$ and $T_2>T_1>1$, Banks \cite[Theorem~1.2, (1.3)]{banks} gives
\[
 \sum_{T_1<\Im\rho<T_2}M(\rho)p^\rho
 =-\frac{T_2-T_1}{2\pi}(\log p)A+O_{p,q,v}(\log(2T_2)).
\]
The sum uses distinct zeros. In the formula for each character the multiplicity is included. Of Banks's three errors the first two are bounded at this fixed prime, since its distance to any other prime power is positive. For the primitive principal character use Landau's formula \cite[(1.2)]{banks} at the two endpoints. The possible endpoint cost is $O(\log T_2)$: for $\zeta$ this follows by differencing its zero-counting formula at $T\pm1$ \cite[Corollary~1.2]{hsw}. For the other characters, take real parts in the local logarithmic derivative at $2+iT$ \cite[Lemma~2.2]{banks}; its left side is bounded by the absolute Euler series and each zero within one unit of $T$ contributes at least $1/5$. This also proves the claimed bound on $M$. Now choose $T_{1,2}=T\mp K\log T$ with $K$ large enough that the leading term exceeds the error in modulus. For negative ordinates apply the positive-ordinate argument to $w_\chi=\overline{v_{\bar\chi}}$ and conjugate the resulting zero, using $L(\bar s,\bar\chi)=\overline{L(s,\chi)}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-sf-residue-boundary}]
If $f=c$ is constant, the product is the $c$th power of $L(s,\chi_0)/L(bs,\chi_0)$, with denominator $1$ for $b=\infty$. A meromorphic function has discrete divisor and is nonzero away from it, so a local logarithm can be continued along a path to any regular nonzero point of the imaginary axis.

Let $f$ be nonconstant and $h$ the exponent of $G$. If $f(a)=f(a^\ell)$ for each prime $\ell\mid h$ and every $a$, iteration gives $f(a)=f(a^h)=f(1)$ for every $a$. Choose $\ell$ for which this fails. At $n=\ell^j$ with $j$ sufficiently large,
\[
 K_n(a)=c\bigl(f(a)-f(a^\ell)\bigr),\qquad
 c=\begin{cases}1-b,&b\text{ is a finite power of }\ell,\\1,&\text{otherwise}.\end{cases}
\]
Indeed the only square-free divisors of $n$ are $1,\ell$. If $b\mid n$ eventually then $b$ is a power of $\ell$ and the same two terms occur at $n/b$. Thus the Fourier vector $v=\widehat K_n$ is fixed and nonzero. Apply Lemma~\ref{lem-sf-zero-independence} at $T=|t|\ell^j$ with the appropriate sign, for $t\ne0$. Let $\rho_j$ be a detected zero. By Alp\"oge's theorem \cite{AlpogeGRH2026}, $\Re\rho_j=1/2$. At $z_j=\rho_j/\ell^j$, a zero of $L(mz_j,\chi)$ in the positive half-plane must have $\Re(mz_j)=1/2$, so $m=\ell^j$. The point is nonreal, hence no pole contributes. Proposition~\ref{thm-sf-positive-continuation} gives
$\kappa_j=M(\rho_j)/\ell^j$. Both estimates follow since $\log T=O_t(j)$. For $t=0$ fix any one detected nonreal zero and repeat the same calculation at its dilates.

For large $j$ the residue $\kappa_j$ is nonzero and has modulus below one. The logarithmic derivative of the continued product is a single-valued meromorphic function on $\Re s>0$, by differentiating the locally normal logarithmic tail and the finite sum. Its residue at $z_j$ is $\kappa_j$. If any branch extended meromorphically across $it$, its logarithmic derivative would coincide with this function on the connected intersection of a disc with the positive half-plane. All residues of the logarithmic derivative of a meromorphic function are integers. This contradicts the residues at $z_j\to it$.
\end{proof}

For $q=4$, $f=1_{\{3\}}$, we have $f(3)-f(3^2)=1$. For $b=2$, $K_{2^j}(3)=-1$ for every $j\ge2$, whereas a constant $f$ gives $K_{2^j}=0$ at these same dilations. The contrast already occurs in a group of order two. For the unrestricted denominator product on $R$, write $B_R(s)=\prod_{p\bmod q\in R}(1-p^{-s})^{-1}$. The square-free identity $F_{2,1_R}(s)=B_R(s)/B_R(2s)$ follows factor by factor. For the nonsplit primes of a quadratic character $\chi$, $B_R(s)^2/B_R(2s)=L(s,\chi_0)/L(s,\chi)$, by the same calculation. This is Hashimoto's quadratic dilation identity \cite[Theorem~2.1, p.~3]{hashimoto}. The exponent argument above controls cancellation for arbitrary $R$.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, proved the results and wrote the paper, except the paragraph \emph{Arithmetic input} and the credit for it in the abstract, which Gemini~4 Neon (Google) at extra high effort wrote; Gemini also proofread the whole paper. No human has checked this paper. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\end{document}